\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}

\allowdisplaybreaks[1]
\newcommand{\eps}{\varepsilon}
\newcommand{\vp}{v_p}

\title[An exceptional prime and binomial moments]{An exceptional prime and reciprocal binomial moments at discriminant \texorpdfstring{$-267$}{-267}}
\date{December 29, 2026}
\hypersetup{pdftitle={An exceptional prime and reciprocal binomial moments at discriminant -267},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
The inert product in Zhi-Hong Sun's Conjecture 5.41 has valuation $-43$ at the admitted prime five. We determine the valuations at every prime-power length for a family of nonunit denominators and obtain a convergent expansion of the reversed sum. For the denominator $(-300)^3$ we give the corrected product at inert primes above five and evaluate the four moments in each split genus. A third digit of the second reciprocal moment records the contribution of the upper endpoint. The ordinary calculation uses the exceptional order $1/3$ in the modular equation at level three.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Zhi-Hong Sun \cite[Conjecture 5.41, p.~2769]{aims} considers the coefficients
\[
 G_k=\binom{2k}{k}^{\!2}\binom{3k}{k}
 =\frac{(2k)!(3k)!}{(k!)^5},\qquad
 h_k(z)=G_k z^{-k}.
\]
For a nonzero rational $z$, a positive integer $N$ and an integer $j\ge0$, write
\[
 C_j(N,z)=\sum_{k=0}^{N-1}\frac{h_k(z)}{(k+1)^j}.
\]
At $N=p$ use $S=C_0(p,z)$, $C=C_1(p,z)$, $C_2=C_2(p,z)$ and also
\[
 K=\sum_{k=0}^{p-1}k h_k(z),\qquad
 T=\sum_{k=0}^{p-1}\frac{h_k(z)}{2k-1}.
\]
The normalized valuation is $\vp(p)=1$ and $u\equiv v\bmod p^a$ means
$\vp(u-v)\ge a$, even for rational numbers outside $\Zp$.
Our parameter in Sun's problem is $z_0=(-300)^3$. The range $p>3$ in the original statement includes $p=5$. That prime is inert in the field of discriminant $-267$, yet $\vp(z_0)=6$ there. The distinction between a unit and a nonunit denominator changes the location of the terms of lowest valuation.

\subsection{Main results}
We begin with the nonunit range. The limit has a coefficient for each fixed distance from the upper endpoint.
\begin{introtheorem}[Prime-power endpoints]\label{A}
Let $p\ge5$ be prime, $r\ge1$, $N=p^r$ and $m=\vp(z)\ge2$. For every $j\ge0$,
\[
 \vp(C_j(N,z))=(3-j)r-m(N-1),\qquad
 \frac{N^j C_j(N,z)}{h_{N-1}(z)}\equiv1\pmod p .
\]
Moreover the following series converges in $\Zp$ and
\[
 \frac{C_0(N,z)}{h_{N-1}(z)}
 \equiv \sum_{d\ge0}\frac{2(d!)^5 z^d}{(2d+1)!(3d+2)!}\pmod{p^r}.
\]
For $p\ge7$ the valuation and the first congruence also hold when $m=1$.
\end{introtheorem}
The proof in Section~\ref{rev} uses Legendre's factorial formula. It also provides an example where a single factor of five is insufficient.

\begin{introtheorem}[The inert product]\label{B}
Take $z=z_0$ and a prime $p>3$ with Legendre symbol $\leg{-267}=-1$. Then
\[
 \begin{cases}
 v_5(SC)=-43,&p=5,\\[2pt]
 SC\equiv \dfrac{684107}{178}p^2\pmod {p^3},&p>5.
 \end{cases}
\]
In particular the first case contradicts the literal part (iii) of \cite[Conjecture 5.41]{aims}.
\end{introtheorem}
See Sections~\ref{rev} and \ref{inert}. The exceptional unit base at $p=53$ needs a separate calculation because the slope of the normalized Ramanujan weight is divisible by $53$.

\begin{introtheorem}[Split values with a third digit]\label{C}
Let $z=z_0$, $p>5$ be prime and
$\left(\frac p3\right)=\left(\frac p{89}\right)=\eps\in\{1,-1\}$. Set $e=2-\eps$.
There exist integers $x,y$ with
\[
 4p=e x^2+(267/e)y^2.
\]
For any such choice write $Y=y^2/e$, $W=267Y$, $\lambda=108/z$,
$\sigma=2/9$, $\rho=827/14151$ and $b=(4/\lambda-4)\rho$.
Modulo $p^3$ one has
\begin{align*}
 S&\equiv\eps\left(e x^2-2p-\frac{p^2}{e x^2}\right),
 &K&\equiv \rho(\eps p-S),\\
 C&\equiv\eps\left(-\frac{2052321}{2}Y+2p\right)-p^2,\\
 T&\equiv\eps\left(\frac{8910623}{37500}Y-\frac{2118511}{1125000}p
                  -\frac{3721}{1125000}\frac{p^2}{Y}\right).
\end{align*}
At the same precision,
\begin{align*}
 C_2&\equiv\eps\left(\frac{113759157}{4}Y-131489p
            +\frac{(b-2)p^2}{2\sigma W}\right)\\
 &\hspace{14mm}-(2+1/\sigma)p^2-pz^{1-p}\pmod{p^3}.
\end{align*}
\end{introtheorem}
Sections~\ref{ordinary} and \ref{evaluation} prove Theorem~\ref{C}. The first two clauses of Sun's conjecture ask for $S,C,T$ to this precision and $C_2$ modulo $p^2$. The prime $89$ satisfies none of the three character conditions.

\subsection{Earlier work}
The obstruction at five was already recorded as entry AT-262 in the public
Supercongruences Atlas \cite{atlas}. This reference records the prior computation. We prove the obstruction in Section~\ref{rev} and then establish the corrected congruences. Sun's Remark 5.8 records his prime-level antecedent and the conjectures of Zhi-Wei Sun at the next precision. Chan and Cooper \cite[Theorem 2.1, Table 5]{cc} give the complex multiplication (CM) point and classical weighted series. The supersingular inputs are due to Chisholm, Deines, Long, Nebe and Swisher \cite[Theorems 1 and 2]{cd}. On the ordinary side we use the modular polynomial method of Beukers \cite{beu}. The moment product is a specialization of Zhi-Hong Sun's identity \cite[Theorem 2.1]{sunII}. Our derivation uses the finite differential in \cite[Section 3, Proposition 3.1]{periods} to keep the two endpoints visible. We give the specialization, the exceptional-prime calculation, the extra digit and the nonunit analysis without a claim of priority for the underlying identities.

\section{Proof strategy and dependencies}
The two unit-base arguments use different data from the same level-three parameter. The product identity avoids division by $S$ on the supersingular branch.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,box/.style={draw,thin,rounded corners=1pt,align=center,inner sep=4pt,font=\small},ext/.style={box,draw=citeblue,dashed},result/.style={box,thick,fill=black!6},arr/.style={-{Stealth[length=2.1mm]}}]
\node[box] (v) at (-4.9,0) {Factorial loss\\Lemma~\ref{loss}};
\node[ext] (c) at (0,0) {CM value and weight\\Chan--Cooper \cite{cc}};
\node[ext] (b) at (4.8,0) {Modular equation\\Beukers \cite{beu}};
\node[result] (a) at (-4.9,-1.7) {Theorem~\ref{A}};
\node[ext] (s) at (0,-1.7) {Supersingular input\\\cite[Thms.~1--2]{cd}};
\node[box] (k) at (4.8,-1.7) {Unit root and slope\\Section~\ref{ordinary}};
\node[box] (ex) at (-4.9,-3.4) {$p=5,53$\\Sections~\ref{rev}, \ref{inert}};
\node[box] (u) at (1.6,-3.4) {Product and endpoints\\Lemma~\ref{moment}, cf.\ \cite{sunII}};
\node[result] (ib) at (-2,-5.1) {Theorem~\ref{B}};
\node[result] (oc) at (4.8,-5.1) {Theorem~\ref{C}};
\draw[arr](v)--(a);\draw[arr](a)--(ex);\draw[arr](ex)--(ib);
\draw[arr](c)--(s);\draw[arr](c)--(k);\draw[arr](b)--(k);
\draw[arr](s)--(ib);\draw[arr](k)--(oc);
\draw[arr](u)--(ib);\draw[arr](u)--(oc);
\end{tikzpicture}
\end{center}
Dashed boxes give external inputs, thin boxes give intermediate calculations, and thick boxes give the main statements. The numerical tests outside the proof at $53$ are independent checks.

\section{Reversal at a nonunit denominator}\label{rev}
Fix $N=p^r$ and $0\le d<N$. The term at distance $d$ from the last term has relative size determined by a small factorial quotient. Write
\[
 D_d=\vp\left(\frac{(2d+1)!(3d+2)!}{(d!)^5}\right).
\]
\begin{lemma}\label{loss}
For $p\ge5$,
\[
 \vp(G_{N-1-d})=3r-D_d,\qquad
 D_d\le \frac{5d+1}{p-1}.
\]
\end{lemma}
\begin{proof}
For $q=p^i$, $1\le i\le r$, Legendre's formula at $k=N-1-d$ gives
\begin{align*}
 \lfloor 2k/q\rfloor+\lfloor3k/q\rfloor-5\lfloor k/q\rfloor
 &=5\lceil(d+1)/q\rceil-\lceil(2d+2)/q\rceil-\lceil(3d+3)/q\rceil\\
 &=3+5\lfloor d/q\rfloor-\lfloor(2d+1)/q\rfloor-\lfloor(3d+2)/q\rfloor .
\end{align*}
For $i>r$ all factorial arguments are below $q$ on both sides of the desired valuation identity. Summation therefore gives $3r-D_d$. Finally
$\vp(a!)=(a-s_p(a))/(p-1)\le(a-1)/(p-1)$ for $a\ge1$, where $s_p(a)$ is the digit sum in base $p$. Applying this to the numerator alone gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
By the lemma $D_0=0$ and the quotient of the $d$th term counted backwards by the final term of $C_j$ has valuation
\[
 md-D_d+j(r-\vp(N-d)).
\]
For $1\le d<N$ the last summand is nonnegative. If $m\ge2$ then
$md-D_d\ge(3d-1)/4>0$. For $m=1$, $p\ge7$, the bound is $(d-1)/6$, and at $d=1$ the exact value is $1$ since $p\nmid3!5!$. Thus there is a unique lowest term. Its valuation proves the formula, and division by that term gives the first congruence.

For the limit retain $m\ge2$. The ratio of consecutive coefficients is
\[
 G_{k-1}/G_k=\frac{k^3}{6(2k-1)(3k-1)(3k-2)}.
\]
Define $R_d(X)$ by multiplying the right side at $k=X-a$ for $1\le a\le d$. At $X=N$ this is $G_{N-1-d}/G_{N-1}$. At zero it equals
\[
 R_d(0)=\prod_{a=1}^d\frac{a^3}{6(2a+1)(3a+1)(3a+2)}
       =\frac{2(d!)^5}{(2d+1)!(3d+2)!}.
\]
For the last equality, separate the even factors of $(2d+1)!$ and the multiples of three of $(3d+2)!$, retaining the initial factor $2$ in the latter factorial. In particular $\vp(z^dR_d(0))=md-D_d\to\infty$.

For $d\ge1$ put $L=\lfloor\log_p(3d+2)\rfloor$. We have $md-D_d\ge L$.
At $d=1$ this follows from $D_1\le1$. For $d\ge2$,
$3d+2<5^{\lfloor d/2\rfloor+1}$ by checking $2,3$ and increasing $d$ by two. Thus $L\le d/2\le(3d-1)/4$.
If $L\ge r$ both terms with this index, when present, already vanish modulo $p^r$. Otherwise each factor in $R_d(N)/R_d(0)$ is a product of powers of
\[
 1-N/a,\quad 1-2N/(2a+1),\quad
 1-3N/(3a+1),\quad 1-3N/(3a+2).
\]
Every displayed number and its inverse belong to $1+p^{r-L}\Zp$. Multiplying the difference of the ratio and $1$ by $z^dR_d(0)$ gives valuation at least $r$. The term $d=0$ agrees exactly, and $d\ge N$ implies $L\ge r$.
Summing proves the second congruence of Theorem~\ref{A}.
\end{proof}

The extra valuation assumption at five has content. For $z=10$ the coefficients $G_0,\dots,G_4$ are $1,12,540,33600,2425500$, giving $C_0(5,10)=1135/4$ of valuation $1$, although the last term has valuation $-1$.

At $z=z_0$ the same five coefficients give respective valuations
$0,-6,-11,-16,-21$ after division by $z^k$. For $C$ the last valuation drops by one. Theorem~\ref{A} gives, more generally,
\[
 v_5\big(C_0(5^r,z_0)C_1(5^r,z_0)\big)=5r-12(5^r-1).
\]
Since $-267\equiv3\bmod5$ is a nonsquare, the inert assertion applies as printed. At $r=1$ the product has valuation $-43$ whereas $684107\cdot25/178$ has valuation $2$. Their difference has valuation $-43$. This proves the first part of Theorem~\ref{B}.

\section{A product and two endpoint identities}\label{identities}
For a prime $p\ge5$ let $z$ now be a rational $p$-adic unit, $\lambda=108/z$, $\sigma=2/9$ and $C^-=C-h_{p-1}/p$. Put $a_k=G_k/108^k$. We suppress $z$ in $h_k=a_k\lambda^k$. The recurrence is
\begin{equation}\label{ratio}
 (k+1)^3h_{k+1}=\lambda(k+1/2)(k^2+k+\sigma)h_k.
\end{equation}
All five moments are integral at $p$. In $T$ only $k=(p+1)/2$ can cause an issue and the factor $\binom{2k}k^2$ contains $p^2$. For $C$ and $C_2$ the final term is handled below.
\begin{lemma}\label{moment}
One has
\begin{align}
 C^-&\equiv C+p^2,\qquad
 SC^-\equiv S^2+\frac{\lambda-1}{\lambda\sigma}K^2+p^2\pmod{p^3},\label{sc}\\
 T&\equiv 2\sigma\lambda C^-+2(\lambda-1)K-S\pmod{p^3},\label{tt}\\
 C_2&\equiv \frac{2-2/\lambda}{\sigma}K-\frac S\sigma+
   (2+1/\sigma)C-pz^{1-p}\pmod{p^3}.\label{cc}
\end{align}
\end{lemma}
\begin{proof}
The second identity of \eqref{sc} agrees with \cite[Theorem 2.1]{sunII} at parameter $-1/3$ and denominator $4/\lambda$. We include the details because \eqref{cc} requires an extra digit. For $a=2,3$,
\[
 \binom{ap}p=a\prod_{i=1}^{p-1}(1+(a-1)p/i)\equiv a\pmod{p^2}
\]
by pairing $i,p-i$ in the linear sum. Thus $G_p\equiv12\bmod p^2$ and
$h_p\equiv(\lambda\sigma/2)z^{1-p}\bmod p^2$. At $k=p-1$ the multiplier on the right of \eqref{ratio} reduces to $-\lambda\sigma/2$. It follows that $h_{p-1}\equiv-p^3\bmod p^4$, proving the first assertion.
 
Regard $\lambda$ for a moment as an indeterminate and write $\theta=\lambda d/d\lambda$ and $M=\theta K$. Summing \eqref{ratio}, then summing it after division by $k+1$, gives
\begin{align}
 p^3h_p&=(\lambda-1)\theta M+\tfrac32\lambda M+
    \lambda(\sigma+\tfrac12)K+\tfrac12\lambda\sigma S,\label{m3}\\
 p^2h_p&=(\lambda-1)M+\lambda K/2+\lambda\sigma S-\lambda\sigma C/2.\label{m2}
\end{align}
Indeed $(k+1/2)(k^2+k+\sigma)/(k+1)=k^2+k/2+\sigma-\sigma/(2(k+1))$.
Set
\[
 E=(1-1/\lambda)(2SM-K^2)+SK+\sigma S^2 .
\]
This is a polynomial since $M(0)=K(0)=0$. As $\theta(2SM-K^2)=2S\theta M$, equation \eqref{m3} gives
\begin{align*}
 (\theta+1)E
 &=3SM+2(1-1/\lambda)S\theta M+(1+2\sigma)SK+\sigma S^2\\
 &=2p^3 a_p\lambda^{p-1}S.
\end{align*}
On each monomial of degree $i$ the operator multiplies by $i+1$, whence
\[
 E=2p^3a_p\sum_{k=0}^{p-1}\frac{a_k\lambda^{p-1+k}}{p+k}
 \equiv \sigma p^2\pmod{p^3}.
\]
Here we have specialized back to a unit, used $a_p\equiv\sigma/2\bmod p$ and kept only $k=0$. Multiplying \eqref{m2} by $2S/\lambda$ and collecting terms yields
\[
 \sigma(SC-S^2)-(1-1/\lambda)K^2=E-2p^2h_pS/\lambda .
\]
As $2h_p/\lambda\equiv\sigma\bmod p$, replacement of $C$ by $C^-$ cancels the last term.

To obtain \eqref{tt}, put $J_k=4k^2h_k/(2k-1)$. Then $J_0=0$ and
\[
 J_{k+1}=2\lambda(k+\sigma/(k+1))h_k,\qquad
 J_k=(2k+1+1/(2k-1))h_k.
\]
Summing the difference and using $J_p\equiv-2\lambda\sigma p^2\bmod p^3$ gives \eqref{tt}. Finally,
\[
 \frac{(k+1/2)(k^2+k+\sigma)}{(k+1)^2}
 =k-\frac12+\frac{1/2+\sigma}{k+1}-\frac{\sigma}{2(k+1)^2}.
\]
The divided recurrence gives $ph_p=(\lambda-1)K-\lambda S/2+\lambda(1/2+\sigma)C-\lambda\sigma C_2/2$. Substituting the two-digit value of $h_p$ proves \eqref{cc}.
\end{proof}

\section{The parameter of discriminant \texorpdfstring{$-267$}{-267}}\label{cm}
Hereafter $z=z_0$, $\lambda=-1/250000$. For $\operatorname{Im}\tau>0$ put $q=\exp(2\pi i\tau)$ and
\[
 \eta(\tau)=q^{1/24}\prod_{j\ge1}(1-q^j),\quad
 h=\frac{\eta(3\tau)^{12}}{\eta(\tau)^{12}},\quad
 t=\frac{h}{(1+27h)^2},\quad
 \Theta=q\frac{d}{dq}\log h .
\]
The function $h$ has no index, to distinguish it from the summands. Let
$F(t)=\sum_{k\ge0}G_k t^k$ and $F_p(t)=\sum_{0\le k<p}G_k t^k$.
We use the level-three parametrization in \cite[Appendix C, \S9.3]{beu}.
Write $\Gamma_0(3)$ for the subgroup of $\mathrm{SL}_2(\mathbb Z)$ with lower left entry divisible by three. Then $t$ is a Hauptmodul on its Fricke extension, and
\[
 \Theta=F(t),\quad
 t\Theta^3=(\eta(\tau)\eta(3\tau))^6,\quad
 \frac{t'}{2\pi i t}=\frac{1-27h}{1+27h}\Theta.
\]
The first equality uses the branch at infinity, and primes denote derivatives with respect to $\tau$. The last equality is logarithmic differentiation. The eta transformation gives $h(-1/(3\tau))=1/(729h(\tau))$, whence $\Theta(-1/(3\tau))=-3\tau^2\Theta(\tau)$. On $\Gamma_0(3)$ the character of $\Theta$ is trivial.

Put
\[
 \alpha=(3+\sqrt{-267})/6,\qquad t_0=1/z,\qquad
 \mu=\sqrt{1-108t_0}>0 .
\]
Choose the root in the upper half-plane. This gives $q=-\exp(-\pi\sqrt{89/3})$. The level-three entry $N=89$ of \cite[Table 5, (13)]{cc} gives
\begin{equation}\label{ccram}
 t(\alpha)=t_0,\qquad
 \mu\big(t_0 F'(t_0)+\rho F(t_0)\big)=\frac1{2\pi\operatorname{Im}\alpha}.
\end{equation}
Indeed their $w=h/(1+27h)$ gives $w(1-27w)=t$ and their coefficient is $\binom{2k}{k}(3k)!/(k!)^3=G_k$.
Here $F'$ means differentiation in its argument. The sign of $\mu$ follows from $|q|<10^{-7}$ and
$h=q\prod_{n\ge1}(1+q^n+q^{2n})^{12}$, giving
$|h|\le |q|\exp(24|q|/(1-|q|))$. Thus $(1-27h)/(1+27h)$ at $\alpha$ is positive and its square is $1-108t_0$. Along the radial segment from $0$ to $q(\alpha)$ these bounds imply $108|t|<1/2$. Since $G_{k+1}/G_k<108$, the series gives the same branch throughout, with $|F(t)-1|<1$. In particular $t'(\alpha)\ne0$. Equations \eqref{ccram} and the logarithmic derivative give
\begin{align}
 \delta&=\frac{t_0}{t'(\alpha)}
 \left(\frac{2}{\alpha-\bar\alpha}+\frac{\Theta'(\alpha)}{\Theta(\alpha)}\right)\notag\\
 &=\frac{t_0 F'(t_0)}{F(t_0)}-
   \frac{1}{2\pi\operatorname{Im}\alpha\,\mu F(t_0)}=-\rho .\label{slope}
\end{align}
In particular we can identify the slope over the complex numbers before specializing at a prime.

\section{Inert primes and an exceptional calculation}\label{inert}
We verify the reduction conditions for \cite[Theorems 1 and 2]{cd}.
The two choices of $u$ in $u(1-u)=\lambda/4$ are
$27h/(1+27h)$ and $1/(1+27h)$ at $\alpha$. The cubic model is
\[
 y^2+xy+(u/27)y=x^3,\qquad
 \Delta=(u/27)^3(1-u),\qquad
 j=27(9-8u)^3/(u^3(1-u)).
\]
For $p>5$ both roots are integral and their product is a unit, proving good reduction. Let $J$ denote the classical modular invariant normalized by $J=q^{-1}+744+O(q)$. Then
\[
 J(\tau)=\frac{(1+27h)(1+243h)^3}{h},\qquad
 J(3\tau)=\frac{(1+27h)(1+3h)^3}{h^3}.
\]
For the first equality compare principal parts on $X_0(3)$. The two cusp classes are represented by $\infty,0$ since the denominator of a reduced fraction is either divisible by $3$ or prime to $3$ (complete the pair to the first column of a unimodular matrix in the first case, or use it as the second column in the second case). At infinity $h=q+12q^2+90q^3+O(q^4)$ yields $q^{-1}+744+O(q)$. Applying the Fricke involution gives the second rational function, whose polar part is that of
\[
 h^{-3}+36h^{-2}+270h^{-1}
 =q^{-3}+(-36+36)q^{-2}+(594-864+270)q^{-1}+O(1).
\]
This agrees with $J(3\tau)$. Since $h$ has neither zeros nor poles in the upper half-plane, the difference is holomorphic on the compact curve and vanishes at infinity. The second equality follows by the same involution.
Substitution in the displayed $j$ gives precisely these two values. Both lattices have CM by orders in $\mathbb Q(\sqrt{-267})$, as also follows from $3\alpha^2-3\alpha+23=0$. Thus Deuring's reduction criterion \cite[Theorem 1.1]{deuring} gives supersingular reduction at inert primes.

The parameters for \cite{cd} are $d=3$, $\lambda$ and $a=1/\rho$ since \eqref{ccram} gives the series with weight $1+ak$ after division by $\rho$. Here $\lambda$ is rational with $|\lambda|<1$, and
\[
 1-\lambda=\frac{53^2\cdot89}{250000},\qquad
 a=\frac{3\cdot53\cdot89}{827}.
\]
The prime $89$ is ramified and $827$ splits, since $(827/3)=(827/89)=-1$ in Legendre notation. For an inert prime $p>5$ other than $53$, the two parameters are $p$-adic units and $\mathbb Q(\sqrt{1-\lambda})$ is unramified at $p$. Hence
\[
 S\equiv0,\qquad S+aK\equiv-\leg{1-\lambda}p\pmod{p^2}.
\]
Squaring the second congruence after subtracting $S$ gives $K^2\equiv\rho^2p^2\bmod p^3$. In \eqref{sc} both $S^2$ and $S(C^--C)$ vanish modulo $p^3$. Consequently $SC\equiv Bp^2\bmod p^3$ with
\[
 B=1+\frac{\lambda-1}{\sigma\lambda}\rho^2
 =1+\frac{9\cdot53^2\cdot89}{2}\frac{827^2}{9\cdot53^2\cdot89^2}
 =\frac{684107}{178}.
\]

At $53$, $-267\equiv-2\bmod53$ is a nonsquare. The following complete modular loop gives a short certificate for this isolated case. Set $m=53^3=148877$, $H=1$, $s=c=0$ and, for $k=0,\dots,51$ in increasing order, perform
\[
 s\gets s+H,\qquad c\gets c+H(k+1)^{-1},\qquad
 H\gets H\frac{6(2k+1)(3k+1)(3k+2)}{z(k+1)^3}\pmod m.
\]
By \eqref{ratio} at the start of step $k$ one has $H=h_k\bmod m$. After the loop $S\equiv s+H\equiv129214$ and $C\equiv c-53^2\equiv25262\bmod m$ by \eqref{sc}. Thus
$SC\equiv53^2\cdot46\cdot34\equiv27\cdot53^2=75843\bmod m$.
Since $684107/178\equiv27\bmod53$, this finishes Theorem~\ref{B}.

\section{The ordinary calculation}\label{ordinary}
By quadratic reciprocity $\leg{-267}=(p/3)(p/89)$ in Legendre notation. At a split prime choose $a^2\equiv-267\bmod 4p$ by taking the odd lift of a square root modulo $p$. The form $[p,a,(a^2+267)/(4p)]$ represents $p$, where $[A,B,C]$ denotes $Au^2+Buv+Cv^2$. Translate the first variable to make $|B|\le A$, then interchange the variables when $C<A$. Each interchange lowers $A$. In reduced form $3A^2\le267$, and checking odd $|B|\le A$ with $4A\mid B^2+267$, $C\ge A$, gives only
\[
 [1,1,67],\qquad [3,3,23]
\]
up to reversing the middle sign. Completing the square with $x=2u+v$, $y=v$ gives the two representations of Theorem~\ref{C}. Modulo three the first gives a square and the second a nonsquare. Each of $x,y$ is prime to $p$, for if one vanished modulo $p$ so would the other, contradicting $p^2\nmid4p$. Also $14151=3\cdot53\cdot89$ is a unit at every split prime under consideration.

\subsection{Specialization of a modular equation}
The normalized order of the zero of $\Theta$ at the pole of $t$ is exactly $1/3$ by the eta identity in Section~\ref{cm}. Thus the strict inequality in the usual derivative theorem of \cite{beu} deserves attention.
For $p>5$ use the polynomial of \cite[(6), Proposition 5.1 and proof of Theorem 6.1]{beu}
\[
 P(X,t)=\left(1-X\frac{\Theta(p\tau)}{\Theta(\tau)}\right)
 \prod_{i=0}^{p-1}\left(p^2-X\frac{\Theta((\tau+i)/p)}{\Theta(\tau)}\right).
\]
Here $p\nmid3$, the eta identity rules out other zeros, and the integral series $t=q+O(q^2)$ and $\Theta=1+O(q)$ apply at the single cusp of the Fricke extension. Parts (i)--(iii) of that proposition, used also at the boundary order in Section 6 of \cite{beu}, yield $P\in\mathbb Z[X,t]$,
\[
 P\equiv X^p(A(t)+B_1(t)X)\pmod{p^3},\qquad B_1\equiv1\pmod p.
\]
The formal root $R=\Theta(\tau)/\Theta(p\tau)$ has constant term one. At order $1/3$ the possible correction to $F_p$ is $(G_p-G_1)t^p$ by \cite[Theorem 6.1, Corollary 6.2]{beu}. In this case $G_p=\binom{2p}p^2\binom{3p}p\equiv12=G_1\bmod p^3$. Indeed $\sum_{i=1}^{p-1}i^{-2}\equiv0\bmod p$ by summation over the multiplicative group. Pairing $i$ and $p-i$ gives $2\sum i^{-1}\equiv-p\sum i^{-2}\bmod p^2$, so the linear and quadratic corrections in the product for $\binom{ap}p$ in Lemma~\ref{moment} both vanish modulo $p^3$. Thus $R\equiv F_p(t)\bmod p^3$. Substitution of $R$ and division by $R^p$ prove the polynomial congruence
\[
 A+B_1 F_p\equiv0\pmod{p^3}.
\]
Let $X(t)$ be a local root taking an algebraic unit value $v$ at $t_0$ in the chosen $p$-adic embedding. Evaluating the two polynomial congruences gives $v\equiv F_p(t_0)$. Differentiating them coefficientwise and then evaluating gives
\[
 P_X(v,t_0)\equiv v^p B_1(t_0),\qquad
 P_t(v,t_0)\equiv v^p(A'+B_1'v)(t_0)\equiv-v^p B_1(t_0)F_p'(t_0)\pmod{p^3}.
\]
Implicit differentiation is valid because $P_X$ is a unit. We obtain $X'(t_0)\equiv F_p'(t_0)\bmod p^3$ without substituting a unit in an infinite formal series.

\subsection{The branch and its derivative}
We spell out the matrix in the argument of \cite[proofs of Theorems 1.16 and 1.22]{beu}. Put
\[
 \xi=c\alpha+d=\frac{ex+y\sqrt{-267}}{2},\quad
 c=3y,\quad d=(ex-3y)/2.
\]
The norm equation implies equal parity of $x,y$, so $d$ is an integer divisible by $e$. Since $\xi\bar\xi=ep$, choosing the sign of $y$ makes $\xi$ a unit at the fixed place above $p$. Put $u=-c$, $w=d+c$. Then $u\alpha+w=\bar\xi$, $e\mid w$ and $\gcd(u/e,w)=1$. Indeed a common prime would divide $p=(u/e)u|\alpha|^2+(d/e)w$, since $3|\alpha|^2=23$. This would force $p\mid c,d$, contrary to the norm. Choose $a,b_0\in\mathbb Z$ with $e\mid a$ and $aw-b_0u=e$ by B\'ezout. Then
\[
 \gamma=\begin{pmatrix}a&b_0\\u&w\end{pmatrix},\qquad
 \gamma\alpha=\frac{\alpha+l}{p},\qquad
 l=\frac{-ac|\alpha|^2+b_0d}{e}\in\mathbb Z .
\]
The middle equality follows on multiplying numerator and denominator by $\xi$ and using $\alpha^2=\alpha-|\alpha|^2$. If $e=1$ then $\gamma\in\Gamma_0(3)$. For $e=3$ the product $\gamma\left(\begin{smallmatrix}0&-1\\3&0\end{smallmatrix}\right)^{-1}$ lies in $\Gamma_0(3)$, since its first column is $(-b_0,-w)^t$ and the other is $(a/3,u/3)^t$. Thus
\[
 \Theta(\gamma\tau)=\frac{\eps}{e}(u\tau+w)^2\Theta(\tau).
\]
Periodicity permits any integer $l$ in the root
$X(t(\tau))=p^2\Theta(\tau)/\Theta((\tau+l)/p)$.
At $\alpha$ this gives $v=\eps\xi^2/e$. Differentiating the transformation, with $L=\Theta'/\Theta$ and $\gamma'=e/(u\tau+w)^2$, gives
\[
 e L((\alpha+l)/p)=2u\bar\xi+\bar\xi^2 L(\alpha).
\]
Consequently
\begin{align*}
 t_0 X'(t_0)
 &=v\frac{t_0}{t'(\alpha)}
 \left((1-\bar\xi/\xi)L(\alpha)+2c/\xi\right)\\
 &=v(1-\bar\xi/\xi)\delta=(v-\eps p)\delta .
\end{align*}
Here $\xi-\bar\xi=c(\alpha-\bar\alpha)$. By \eqref{slope} and the specialization just proved,
$S\equiv v$ and $K\equiv\rho(\eps p-S)\bmod p^3$. We did not divide by $827$.
Since $\xi+\bar\xi=ex$ and $\bar\xi=ep/\xi$, squaring the sum gives
\[
 \xi^2/e=ex^2-2p-ep^2/\xi^2
 \equiv ex^2-2p-p^2/(ex^2)
 \equiv-W+2p+p^2/W\pmod{p^3}.
\]
The first reduction uses $\xi\equiv ex\bmod p$, and the second uses $ex^2=4p-W$.

\section{Evaluation of the reciprocal weights}\label{evaluation}
All congruences in this section have modulus $p^3$ unless specified otherwise. Since $S$ is a unit at a split prime, \eqref{sc} gives
\begin{align*}
 SC^-&\equiv S^2+(B-1)(\eps p-S)^2+p^2,\\
 C^-&\equiv B S-2\eps(B-1)p+B p^2/S
 \equiv\eps(A_1Y+2p),\qquad A_1=-267B=-2052321/2 .
\end{align*}
The last equality uses $1/S\equiv-\eps/W\bmod p$. The two terms in $p^2/W$ cancel. Subtracting $p^2$ gives $C$. Put $c_1=2(\lambda-1)\rho=-43831/375000$. Inserting $C^-$ into \eqref{tt} yields
\[
 T\equiv2\sigma\lambda C^-+c_1\eps p-(1+c_1)S.
\]
Thus the coefficients of $Y,p,p^2/Y$ after division by $\eps$ are
\begin{align*}
 2\sigma\lambda A_1+267(1+c_1)&=8910623/37500,\\
 4\sigma\lambda-c_1-2&=-2118511/1125000,\\
 -(1+c_1)/267&=-3721/1125000 .
\end{align*}
For $C_2$, equation \eqref{cc} becomes
\[
 C_2\equiv\frac{b-2}{2\sigma}S-\frac{b}{2\sigma}\eps p
       +(2+1/\sigma)C-pz^{1-p},\qquad b=-175324/3 .
\]
The coefficients of $\eps Y$ and $\eps p$ are respectively
\[
 \frac{267(2-b)}{2\sigma}+(2+1/\sigma)A_1=\frac{113759157}{4},
 \qquad 4+\frac{b}{2\sigma}=-131489 .
\]
The remaining terms are $\eps(b-2)p^2/(2\sigma W)$ from $S$, $-(2+1/\sigma)p^2$ from $C$, and $-pz^{1-p}$ from the upper endpoint. This proves Theorem~\ref{C}. Reducing modulo $p^2$ replaces the last term by $-p$, so the coefficients of $p$ are $-131490$ and $131488$, respectively, as in \cite[Conjecture 5.41]{aims}.

\section{Examples and scope}\label{examples}
The two choices $x=y=1$ give $p=67$ and $p=23$ in the first and second genera, respectively. Direct evaluation gives the following least nonnegative residues modulo $p^3$.
\[
\begin{array}{c|rrrrr}
 p&S&K&C&C_2&T\\\hline
 67&296141&12580&22155&128621&121453\\
 23&4275&3323&6886&11187&3222\\
 53&129214&11856&25262&6846&110791
\end{array}
\]
The last row is the inert exception. At $827$, the second genus has $(x,y)=(19,5)$ and the formula for $K$ retains the zero of the numerator of $\rho$. The endpoint theorem treats all heights for nonunit denominators. It gives no prime-power extension of the ordinary CM evaluation.

\clearpage
\section{Code and reproducibility}
The reproducibility archive, including the source code, test vectors and reference outputs, is deposited at Zenodo: \href{https://doi.org/10.5281/zenodo.25756211}{doi:10.5281/zenodo.25756211}.

The accompanying script \texttt{endpoint.py} uses integer binomial coefficients and rational arithmetic to check the valuation, the series and the unit formulas. It checks all primes from $7$ to $211$, with only the finite identity at $89$, and also $827$. A second program, \texttt{reversal.py}, checks 126 rational test cases for Theorem~\ref{A}, including $j=6,10$ and denominators of valuation one when $p\ge7$. The displayed loop for $53$ is sufficient to reproduce the only isolated enumeration used in the proof. The accompanying CPU and CUDA comparison evaluates the five original sums at every prime $7\le p\le1200$. The program \texttt{aims\_check.py} checks 99 split and 93 inert primes against the stated formulas and the product identity alone at $89$. These finite comparisons provide no implication for larger primes.

\section{Provenance statement}
The manuscript draws on the authors' earlier work on reciprocal moments. ChatGPT and Codex assisted with mathematical derivations, adversarial checks, software and drafting. No independent human verification or formal proof certification of this version is asserted.

\end{document}